\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Rea}{Re}
\newcommand{\ii}{\mathrm i}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\DD}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\SSS}{\mathcal S}
\newcommand{\eps}{\epsilon}
\newcommand{\bstar}{\beta_*}
\newcommand{\Kcan}{K_{\mathrm{can}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Frob}{\mathrm F}
\newcommand{\rel}{\mathrm{rel}}

\newcommand{\loc}{\mathrm{loc}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\hypersetup{pdftitle={A five-body threshold for the locality cost of exact Gibbs stabilization},pdfauthor={Mark Gladden},pdfsubject={C175 / DOT-AX-002\_ULTRA\_C006-01}}
\title{A five-body threshold for the locality cost of exact Gibbs stabilization}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Exact Gibbs stationarity does not determine how locality is shared between coherent control and noise. For two Heisenberg trimers joined by an isotropic coupling $\eps$, at inverse temperature $\bstar=\log2/2$, we determine the least dissipative departure from adjacent-pair support. The cost is a squared Hilbert--Schmidt tail, minimized over all ordinary-trace-centered jump representations and individual pair assignments at fixed noise weight. Its optimal order is $\Theta(\eps^2)$ for canonical Hamiltonians of Pauli body count at most four, but $\Theta(\eps^4)$ when five-body control is allowed; the latter is also the unrestricted optimum. Both orders remain attainable with the same uniform trace-norm relaxation bound. A complete first-response obstruction and a conserved-observable witness give the lower bounds. Positive local families and analytic correction of their jump factors give matching upper bounds; a finite symmetry average reduces the quartic construction to five-body control. The lower bounds require no symmetry, continuity, or coherent-strength bound on competitors. The theorem holds on an existential sufficiently small two-sided interval in this fixed six-spin system. Repaired jumps may have global support.
\end{abstract}
\vspace{0.4em}
]
\section{Introduction}\label{sec:intro}
An interacting Gibbs state specifies a target density matrix, not a unique mechanism for preparing it. A Markovian generator can combine coherent control with dissipative channels, and these two parts need not have the same locality. Can allowing more-body coherent terms reduce how far the noise must depart from local support, even when the target must be stationary exactly?

We give a sharp answer for two weakly joined Heisenberg trimers. Each jump is assigned to one adjacent pair, and its squared distance from that pair algebra is summed and minimized over equivalent jump representations. At fixed total noise weight, the optimum is quadratic in the joining strength $\eps$ for every canonical Hamiltonian of body count at most four. Five-body control lowers it to quartic order, the optimum even for unrestricted coherent control. The same distinction holds when a common relaxation bound is imposed. ``Five-body'' concerns the coherent Hamiltonian, not the support of the final jumps.

\paragraph{What coherent control can change.}
A Hamiltonian commutator changes a state's eigenvectors but cannot cancel dissipative response within an equal-eigenvalue block. Linowski, Rudnicki, and Gneiting make this spectral stabilizability criterion precise~\cite{Linowski2023}. Here the challenge is to satisfy that population constraint with a \emph{positive, pair-supported} dissipative family. A suitable family cancels the first-order population response; spectral compensation and a second-order correction of its jump factors then produce a quartic squared tail. A different obstruction proves that four-body control cannot accomplish this reduction. Section~\ref{sec:main} organizes these two directions of the proof.

\paragraph{Relation to inverse design.}
Souza and Iemini formulate Lindbladian reverse engineering as a null-space problem with real Hamiltonian coefficients and a positive semidefinite dissipative matrix~\cite{SouzaIemini2025}. Their examples also explore replacing dissipative channels by longer-range coherent interactions. Thus the general exchange between coherent and dissipative resources is not new here. Our result quantifies an exact, representation-independent tail optimum over the complete competitor class and identifies a sharp body-count threshold, rather than demonstrating feasibility within a chosen ansatz.

Tupkary, Dhar, Kulkarni, and Purkayastha use semidefinite optimization to test compatibility of local dissipation, conservation laws, and thermalization~\cite{Tupkary2024}. Their small parameter controls system--bath coupling, and dissipation is confined to the bath-exposed subsystem. Here $\eps$ instead joins two parts of the target Hamiltonian, all five adjacent pairs are available as noise cores, and stationarity is exact at each nonzero $\eps$. Guo, Hart, Chen, Friedman, and Lucas develop broader constructions with known stationary states, including dynamics beyond Davies generators~\cite{Guo2025}. Their distinction between general constructions and local constructions adapted to special target structure is also important here.

\paragraph{Which notion of locality?}
Three choices delimit this problem. First, we use the ordinary-trace-centered canonical Hamiltonian~\cite{HaydenSorce2022}; coherent body count cannot be hidden in scalar parts of jumps. Second, we require only stationarity of the \emph{total} generator, not detailed balance or termwise frustration-free stabilization. The structural restrictions of Johnson, Ticozzi, and Viola on frustration-free quasi-local stabilization therefore concern a different class~\cite{Johnson2016}. Third, the dissipative resource measures distance from individually assigned fixed patches. Exact Gibbs samplers can instead have quasi-local terms with controlled tails, as in Chen, Kastoryano, Brand\~ao, and Gily\'en~\cite{Chen2025}, or finite-jump constructions satisfying KMS detailed balance, as in Ding, Li, and Lin~\cite{Ding2025}. Those locality conclusions do not confine every jump to one of our fixed pairs. Our finite-system lower bounds do not obstruct these constructions.

The article proceeds from the model and resource definitions to the threshold theorem, the two local residual obstructions, and the positive constructions. The appendices supply the finite prescriptions and analytic joins. Section~\ref{sec:verification} distinguishes ordinary proofs, exact computations, and the inherited formal-verification scope. 

\section{Model and intrinsic locality cost}\label{sec:model}
\subsection{A fixed six-spin Gibbs family}
On $(\mathbb C^2)^{\otimes6}$, put
\begin{align}
 h_{ij}&=X_iX_j+Y_iY_j+Z_iZ_j,\\
 H(\eps)&=h_{12}+h_{23}+h_{45}+h_{56}+\eps h_{34},\\
 \rho(\eps)&=\frac{\exp[-\bstar H(\eps)]}{\Tr\exp[-\bstar H(\eps)]},
 \qquad \bstar=\frac{\log2}{2}.\label{eq:model}
\end{align}
The coupling $\eps$ is real and may have either sign. All claims below concern this fixed temperature and these fixed internal bonds. This temperature makes the endpoint Gibbs spectral weights rational, enabling exact finite certificates; it is not a variable in the theorem. The five allowed noise-core patches are
\begin{equation}
 \PP=\{12,23,34,45,56\}.\label{eq:patches}
\end{equation}
They do not restrict the support of the repaired jumps. Figure~\ref{fig:model} distinguishes the weak physical bond from the allowed noise cores.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.7cm,font=\small]
\foreach \i in {1,...,6}{\node[circle,draw,fill=white,inner sep=2pt] (s\i) at (\i,0) {$\i$};}
\foreach \a/\b in {1/2,2/3,4/5,5/6}{\draw[thick] (s\a)--node[above]{$1$}(s\b);}
\draw[thick,blue!55!black] (s3)--node[above]{$\eps$}(s4);
\node[font=\footnotesize] at (2,-0.75) {left trimer};
\node[font=\footnotesize] at (5,-0.75) {right trimer};
\foreach \a/\b in {1/2,2/3,3/4,4/5,5/6}{
 \draw[black!55] (\a,-1.25)--(\a,-1.45)--(\b,-1.45)--(\b,-1.25);
 \node[font=\scriptsize,below] at ({(\a+\b)/2},-1.45) {$\a\b$};}
\node[font=\footnotesize] at (3.5,-2.25) {allowed pair cores, also at $\eps=0$};
\end{tikzpicture}
\caption{Two Heisenberg trimers joined by the bond $\eps h_{34}$. All five adjacent pairs are allowed noise-core patches, including $34$ at $\eps=0$. A canonical Hamiltonian of body count $m$ may act on any $m$ sites, not only a contiguous interval. The tail is measured outside each jump's individually assigned pair.}
\label{fig:model}
\end{figure}

We work in the Schr\"odinger picture:
\begin{equation}
 \begin{aligned}
 \LL(A)&=-\ii[\Kcan,A]+\sum_j\DD_{L_j}(A),\\
 \DD_L(A)&=LAL^\dagger-\tfrac12\{L^\dagger L,A\}.
 \end{aligned}
 \label{eq:gksl}
\end{equation}
$H(\eps)$ defines the target state; it is not the control Hamiltonian $\Kcan$ in~\eqref{eq:gksl}. In particular, $\Kcan$ need not equal or commute with $H(\eps)$. Every $L_j$ is centered by \emph{ordinary} trace, $\Tr L_j=0$. The corresponding $\Kcan$ is unique modulo scalars~\cite{HaydenSorce2022}; centering a noncanonical presentation includes its coherent gauge correction. Appendix~\ref{app:gauge} records the sign convention.

Let $\HH_{\le m}$ be the real span of Hermitian Pauli strings with at most $m$ nonidentity sites, including the identity. Body count is not interaction diameter. In particular, $\HH_{\le4}$ includes terms on all nonadjacent triples and quadruples. There is no bound on their coefficients.

\subsection{Optimize over representations, not only supports}
Use the normalized Hilbert--Schmidt inner product and weight
\begin{equation}
 \langle A,B\rangle_2=\frac{\Tr(A^\dagger B)}{64},\qquad
 W(\LL)=\sum_j\norm{L_j}_2^2.
 \label{eq:weight}
\end{equation}
Write $\norm{\cdot}_{\Frob}$ for the unnormalized Frobenius norm, $\norm{\cdot}_1$ for the Schatten trace norm, and $\norm{\cdot}_{\op}$ for the operator norm. Thus $\norm{A}_{\Frob}=8\norm A_2$. Trace-norm distances in this paper are not divided by two.

For $X\in\PP$, let $P_X$ be the orthogonal projection in traceless operator space onto the operators supported on $X$. The canonical covariance is $C=\sum_j|L_j\rangle\langle L_j|$, with $\Tr C=W$. Define
\begin{equation}
 \tau_2(\LL)=\inf_{\{L_j,X_j\}}
       \sum_j\norm{(I-P_{X_j})L_j}_2^2.
 \label{eq:tail}
\end{equation}
The infimum ranges over \emph{all} centered factorizations of the same covariance and all assignments $X_j\in\PP$. It is therefore a property of the generator, not of a preferred list of jumps. Equivalently,
\begin{equation}
 \tau_2(C)=\min_{\substack{C_X\succeq0\ (X\in\PP)\\\sum_X C_X=C}}
       \sum_{X\in\PP}\Tr[(I-P_X)C_X].
 \label{eq:sdp}
\end{equation}
The variables $C_X$ act on the entire traceless operator space; they are not required to have range inside the patch. Grouping factors by assignment proves one direction of~\eqref{eq:sdp}; factoring each positive $C_X$ proves the other. The feasible set is compact, so the minimum is attained.

Projection outside the \emph{linear span} of all pair algebras is a different, weaker quantity. For example, the rank-one covariance of $L=Z_1+Z_3$ lies in that span, but no allowed pair contains both sites. Every factor of this rank-one covariance is proportional to $L$; hence $W=2$ and $\tau_2=1$, whereas projection outside the pair span gives zero. This distinction matters for both bounds.

\subsection{Stationarity and relaxation classes}
Let $\SSS_m(\eps)$ be the set of all GKSL generators with
\begin{equation}
 \LL(\rho(\eps))=0,\qquad W(\LL)=300,\qquad
 \Kcan\in\HH_{\le m}.\label{eq:class}
\end{equation}
We impose no symmetry, regularity in $\eps$, fixed channel count, coherent-strength bound, or proximity to a reference generator. Let $\SSS_{m,\rel}(\eps)$ additionally require, for every density matrix $\sigma$ and every $s\ge0$,
\begin{equation}
 \norm{e^{s\LL}\sigma-\rho(\eps)}_1
 \le\min\{2,48e^{-s/4096}\}.\label{eq:relaxation}
\end{equation}
The value 300 matches the explicit endpoint in Section~\ref{sec:baseline}; fixing this positive weight excludes the zero generator and fixes the time normalization. It is not an additional energy scale. Put
\begin{equation}
 \begin{aligned}
 F_m(\eps)&=\inf_{\LL\in\SSS_m(\eps)}\frac{\tau_2(\LL)}{300},\\
 F_{m,\rel}(\eps)&=\inf_{\LL\in\SSS_{m,\rel}(\eps)}\frac{\tau_2(\LL)}{300}.
 \end{aligned}
 \label{eq:optima}
\end{equation}
For $m=0$, the canonical Hamiltonian is scalar and has no dynamical effect; $m=6$ permits arbitrary coherent control.

\section{The coherent body-count threshold}\label{sec:main}
\begin{theorem}[Quadratic and quartic optimal tails]\label{thm:main}
For the family~\eqref{eq:model} there is $\eta>0$ such that, on $0<\abs\eps<\eta$, both classes in~\eqref{eq:optima} are nonempty and
\begin{equation}
 F_m(\eps)\asymp F_{m,\rel}(\eps)\asymp
 \begin{cases}
  \eps^2,&0\le m\le4,\\
  \eps^4,&m=5,6.
 \end{cases}\label{eq:threshold}
\end{equation}
Here $\asymp$ means two-sided inequalities with positive constants independent of $\eps$. The constants are not asserted equal or optimal. The upper families can be chosen real analytic across $\eps=0$. The quadratic family has $\Kcan=0$; the quartic five-body family has at most 528 centered factors, which may be globally supported.
\end{theorem}

The interval in this theorem is \emph{existential}. Some constituent estimates have explicit sufficient radii, but neither their numerical minimum nor the finite-rank calculation supplies a numerical radius for the complete theorem. The conclusion is a body-count threshold for a squared noise-tail resource. It is not a five-site support theorem for the jumps.

The explicit bounds retained for individual ingredients are recorded in Appendix~\ref{app:constants}. They are existence certificates, not practical performance estimates; in particular, they do not give the common interval in Theorem~\ref{thm:main}.

\paragraph{Why the powers are two and four.}
The proof is organized around strict-pair residuals. These auxiliary generators need not be stationary, but every jump is individually pair-supported. At fixed $W=300$, the least residual $\norm{\mathcal G(\rho(\eps))}_1$ is of order $\abs\eps$ under $\Kcan\in\HH_{\le4}$, and of order $\eps^2$ with unrestricted $\Kcan$. The tail transfer in Section~\ref{sec:transfer} squares these residual orders. The upper constructions repair the corresponding local families in factor space and therefore achieve the same squared orders.

Figure~\ref{fig:mechanism} separates the universal lower bounds from the existence constructions. A residual of order $\eps^q$ is repaired by a factor change of the same order; because the tail is squared, its cost is of order $\eps^{2q}$. The matching lower bound comes from projecting \emph{any} proposed stationary generator back to its assigned pairs, not from assuming it resembles the upper construction.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,
 box/.style={draw=black!55,rounded corners=2pt,align=center,text width=3.15cm,inner sep=5pt},
 arr/.style={-{Stealth[length=2mm]},thick}]
\node[box,fill=blue!5,minimum height=2.15cm] (q) {\textbf{Through four bodies}\\[4pt]
Strict-pair residual\\$\Omega(|\eps|)$\\[3pt]
for every competitor};
\node[box,fill=blue!5,minimum height=2.15cm,right=0.25cm of q] (f) {\textbf{Five-body control}\\[4pt]
Strict-pair residual\\$\Omega(\eps^2)$\\[3pt]
for every competitor};
\node[box,minimum height=1.75cm,below=0.55cm of q] (qt) {One repair with $K_{\mathrm{can}}=0$\\$\delta L=O(\eps)$\\[4pt]\textbf{Tail $\Theta(\eps^2)$}};
\node[box,minimum height=1.75cm,below=0.55cm of f] (ft) {Positive first jet and filter\\$\delta L=O(\eps^2)$\\[4pt]\textbf{Tail $\Theta(\eps^4)$}};
\draw[arr] (q.south)--(qt.north);
\draw[arr] (f.south)--(ft.north);
\end{tikzpicture}
\caption{Proof mechanism, not numerical data. In each row, the lower bound holds for every admissible competitor; the upper bound uses one constructed family. The four-body obstruction leaves a first-order strict-pair residual. A different positive endpoint cancels that order under coherent compensation. Factor repair squares the remaining residual order in the tail cost. The eight-transform filter supplies five-body control for the quartic family.}
\label{fig:mechanism}
\end{figure}

\paragraph{Why the threshold is five.}
After symmetry averaging, control of body count at most four has only three-body scalar-chirality directions. The complete first-response calculation shows that none cancels the linear local residual. Conversely, signed time reversal and four global Pauli conjugations remove all coherent weights except three and five from the quartic construction. The obstruction and the construction together establish the threshold; counting the retained Pauli words alone would not do so.

\section{Two local residual obstructions}\label{sec:lower}
\subsection{Four-body control leaves a linear residual}
\begin{proposition}[Complete first-response obstruction]\label{prop:linear}
There are $\gamma>0$ and $\eta_1>0$ such that every strictly pair-supported GKSL generator $\mathcal G$ with $\Kcan\in\HH_{\le4}$ satisfies
\begin{equation}
 \norm{\mathcal G(\rho(\eps))}_1\ge\gamma\abs\eps\,W(\mathcal G),
 \qquad 0<\abs\eps<\eta_1.\label{eq:linear-residual}
\end{equation}
There is no bound on the coherent coefficients and no regularity assumption on how $\mathcal G$ is chosen as $\eps$ varies.
\end{proposition}

\begin{proof}
Average the generator under global $\mathrm{SU}(2)$, physical spin time reversal $\Theta=(\ii Y)^{\otimes6}\mathcal C$ (where $\mathcal C$ is computational-basis complex conjugation), and whole-chain reflection $R$, which sends site $i$ to $7-i$. These transformations preserve $\rho(\eps)$, the pair patches, positivity, centering, and $W$. They cannot increase the trace norm of the Hermitian stationary residual.

The antiunitary transformation sends the Hamiltonian to $-\Theta K\Theta^{-1}$, not $+\Theta K\Theta^{-1}$. Since spin time reversal acts on a weight-$w$ Hermitian Pauli string as $(-1)^w$, the signed coherent average retains only odd weights. Rotation averaging removes weight one. Thus a Hamiltonian of body count at most four reduces to scalar chiralities
\begin{equation}
 C_{ijk}=\sum_{a,b,c}\varepsilon_{abc}\sigma_i^a\sigma_j^b\sigma_k^c,
 \qquad i<j<k.\label{eq:chirality}
\end{equation}
Reflection reverses orientation:
\begin{equation}
 RC_{ijk}R^{-1}=-C_{7-k,7-j,7-i}.
\end{equation}
The twenty triples form ten disjoint reflection pairs. Their differences give the complete ten-dimensional coherent space, including nonadjacent triples.

The full traceless two-spin operator space decomposes under rotations into one scalar, three vector copies, and one rank-two tensor, of dimensions $1+9+5=15$. In the vector basis given by the two single-site spins and their cross product, the symmetry-reduced covariance block has the form
\begin{equation}
 V=\begin{pmatrix}a&d&\ii u\\d&b&\ii v\\-\ii u&-\ii v&c\end{pmatrix},
 \label{eq:vectorblock}
\end{equation}
with two further real scalar and tensor coefficients. Reflection leaves eight coefficients for each of the two reflected outer-pair classes and six for the central pair: twenty-two in total. Two exact single-site allocation gauges leave twenty independent dissipative coordinates. This reduction includes the entire complex pair cone, not only real jumps or a selected ansatz.

Combine these twenty coordinates with the ten chiralities. The real response (Appendix~\ref{app:rank}) in row-major matrix entries is
\begin{equation}
 M(\eps):\mathbb R^{30}\longrightarrow\mathbb R^{4096},
 \qquad M(\eps)=M_0+\eps M_1+O(\eps^2).
 \label{eq:response}
\end{equation}
An exact certificate gives $\rank M_0=17$. If $Z_0$ denotes seventeen selected rows, then all entries satisfy $M_0=UZ_0$ for a fixed rational matrix $U$. A supplied matrix $N$ spans the thirteen-dimensional kernel. For thirteen further selected entries define
\begin{equation}
 QY=Y[r_1]-U[r_1]Y[r_0].
\end{equation}
Then $QM_0=0$ and $QM_1N$ is invertible. Appendix~\ref{app:rank} specifies the rows, the exact determinant test, and independent physical regeneration.

The square matrix
\begin{equation}
 \mathcal B(\eps)=
 \begin{bmatrix}M(\eps)[r_0,:]\\\eps^{-1}QM(\eps)\end{bmatrix}
 \label{eq:desingularized}
\end{equation}
has a removable singularity at zero. Its value there is $[Z_0;QM_1]$, which is invertible by the kernel test. It therefore has a bounded analytic inverse on a two-sided interval of radius $\eta_1\le1$.

Let $w$ be the canonical-weight functional, extended by zero on the coherent coordinates. Every selected entry is bounded by the Schatten trace norm of the physical response; the fixed subtraction $Q$ costs a finite constant. Consequently
\begin{equation}
 \abs{w x}\le C\abs\eps^{-1}\norm{M(\eps)x}_1
 \label{eq:inverseweight}
\end{equation}
for all $x\in\mathbb R^{30}$ and all sufficiently small nonzero $\eps$. Here the last norm is taken \emph{after reshaping to the physical $64\times64$ matrix}, not as an entrywise vector norm. Apply~\eqref{eq:inverseweight} to the averaged physical generator and use residual contraction. This proves~\eqref{eq:linear-residual} with $\gamma=1/C$. The inverse controls the whole variable vector, so unbounded or singular coherent coefficients do not evade the estimate.
\end{proof}

\subsection{A conserved witness for arbitrary control}
\begin{proposition}[Quadratic local residual]\label{prop:quadratic}
There is a Hermitian polynomial observable $\Omega_2(\eps)$ commuting with $H(\eps)$, with $\norm{\Omega_2(\eps)}_{\op}\le K_2$ for the explicit constant in Appendix~\ref{app:constants}, such that every centered operator $A$ supported on one allowed pair satisfies
\begin{equation}
 \begin{aligned}
 \Tr[\Omega_2(\eps)\DD_A(\rho(\eps))]
 &\ge\frac{\eps^2}{24000}\norm A_2^2,\\
 &\quad 0<\abs\eps\le10^{-14}.
 \end{aligned}\label{eq:witness}
\end{equation}
Hence every strictly pair-supported generator, with arbitrary canonical Hamiltonian, obeys
\begin{equation}
 \norm{\mathcal G(\rho(\eps))}_1
 \ge\frac{\eps^2}{24000K_2}W(\mathcal G).
 \label{eq:quadratic-residual}
\end{equation}
\end{proposition}

The witness is a finite combination of twenty conserved polynomial tests. Its exact coefficients cancel response orders zero and one. At order two the full complex pair-response Gram matrix is bounded below by $I/6000$. A separately bounded third coefficient and an analytic remainder preserve the margin, and normalization of the Gibbs state gives~\eqref{eq:witness}. Appendix~\ref{app:witness} gives the construction and bounds. Since $[\Omega_2,\rho]=0$, its response to every coherent commutator vanishes. Trace duality then gives~\eqref{eq:quadratic-residual} without any restriction on $K$.

This is a positive-cone separation argument. The strategy of eliminating the coherent variables and constructing a definite quadratic form on the complete complex jump coefficients has a close antecedent in \v{Z}nidari\v{c}, Benenti, and Casati~\cite[Theorem VII.4 and Appendix A]{Znidari2014}. Their conserved-operator problem is not the present Gibbs-stationarity problem; we use a separately constructed conserved Gibbs-response witness.

\subsection{From residuals to optimized tails}\label{sec:transfer}
Fix any centered factorization and assignment. Write $L_j=A_j+E_j$, where $A_j=P_{X_j}L_j$, and set
\begin{equation}
 T=\sum_j\norm{E_j}_2^2,\qquad
 \sum_j\norm{A_j}_2^2=W-T.
\end{equation}
Keep the same canonical Hamiltonian and replace each jump by $A_j$, obtaining a strictly pair-supported generator $\mathcal G$. The dimension-specific estimate
\begin{equation}
 \norm{\mathcal G(\rho)-\LL(\rho)}_1
 \le64\sqrt{(W-T)T}+128T\label{eq:tail-transfer}
\end{equation}
follows by polarizing the dissipator. Indeed, $\norm A_{\op}\le2\norm A_2$ for a pair operator and $\norm E_{\op}\le8\norm E_2$ globally; the cross response costs at most $4\norm A_{\op}\norm E_{\op}$ and the pure tail at most $2\norm E_{\op}^2$.

Suppose the relevant local obstruction is $\norm{\mathcal G(\rho)}_1\ge a(W-T)$, and put $r=\norm{\LL(\rho)}_1$. Then
\begin{align}
 a(W-T)&\le r+64\sqrt{(W-T)T}+128T,\label{eq:unsquared}\\
 a^2W&\le(a^2+4096+256a)T+2ar.\label{eq:squared}
\end{align}
The second inequality is Young's inequality. Since it holds for every factorization and assignment, $T$ can be replaced by $\tau_2$. Exact stationarity therefore implies
\begin{equation}
 \frac{\tau_2}{W}\ge\frac{a^2}{a^2+4096+256a}.\label{eq:floor}
\end{equation}
Taking $a=\gamma\abs\eps$ proves the four-body quadratic lower bound. Taking $a=\eps^2/(24000K_2)$ proves the unrestricted quartic lower bound. On the stated explicit interval $a\le1$, so the denominator is at most 4353, giving~\eqref{eq:quartic-explicit}.

\section{Positive constructions and exact repair}\label{sec:upper}
\subsection{An explicit local endpoint}\label{sec:baseline}
At $\eps=0$, $\rho_0$ is a product of two trimer Gibbs states. For $H_3=h_{12}+h_{23}$,
\begin{equation}
 \rho_3=\frac I8-\frac7{144}H_3+\frac1{72}h_{13}.
 \label{eq:trimer}
\end{equation}
Its eigenvalues are $1/24$, $1/12$, and $1/3$, with multiplicities four, two, and two. Hence $\rho_0=\rho_3\otimes\rho_3\succeq I/576$.

On each oriented pair $(1,2),(3,2),(4,5),(6,5)$, let $A_a$ and $B_a$ be the first- and second-site Pauli operators, and $C_a=\sum_{bc}\varepsilon_{abc}\sigma^b\otimes\sigma^c$. For $a=x,y,z$ choose
\begin{align}
 l_{1a}&=\sqrt{10}A_a-\frac{3\ii}{\sqrt{10}}C_a,\nonumber\\
 l_{2a}&=\sqrt{11}B_a+\frac{3\ii}{\sqrt{11}}C_a,\label{eq:trimerfactors}\\
 l_{3a}&=\sqrt{31/110}\,C_a.\nonumber
\end{align}
The associated vector covariance is
\begin{equation}
 \begin{pmatrix}10&0&3\ii\\0&11&-3\ii\\-3\ii&3\ii&2\end{pmatrix},
 \label{eq:trimercov}
\end{equation}
whose leading principal minors are $10,110,31$. Direct Pauli multiplication gives $\sum\DD_{l_{ja}}(\rho_0)=0$. There are thirty-six centered factors, and their weight is $4(3\cdot10+3\cdot11+6\cdot2)=300$.

This endpoint supplies both a faithful stationary state and a quantitative single-site Pauli frame. These are the premises for factor repair; primitivity alone would not supply the required surjectivity.

\subsection{Centered repair gives a quadratic tail with no control}
Consider the map from jump-factor variations to the dissipative response at a faithful state. Restrict every variation to ordinary-traceless matrices. If $U_c$ is its derivative, its real adjoint on traceless Hermitian $O$ is
\begin{equation}
 (U_c^*O)_j=2P_0\left(O l_j\rho-\tfrac12l_j\{\rho,O\}\right),
 \label{eq:centered-adjoint}
\end{equation}
where $P_0X=X-\Tr(X)I/64$. The Pauli frame of~\eqref{eq:trimercov} and $\rho_0\succeq I/576$ imply
\begin{equation}
 \norm{U_c^*O}_{\mathrm{family},\Frob}^2
 \ge\frac1{82944}\norm O_{\Frob}^2.
 \label{eq:centered-coercivity}
\end{equation}
Thus $U_c$ is onto, with a right inverse of norm at most 288. Appendix~\ref{app:submersion} proves this estimate, including the scalar cancellation needed for the traceless restriction.

Apply the real-analytic implicit-function construction on the fixed right-inverse slice. Along $\rho(\eps)$ the uncorrected dissipative residual is $O(\eps)$, so the corrected centered factors differ from~\eqref{eq:trimerfactors} by $O(\eps)$. The repaired dissipator fixes $\rho(\eps)$ exactly. It may therefore be combined with $\Kcan=0$, or with the physical $H(\eps)$, without changing stationarity. Normalize the centered weight to 300. The squared assigned tail is $O(\eps^2)$; the retained contraction estimates give~\eqref{eq:quad-explicit}. Because the correction remains in the centered slice, no hidden gauge term enlarges $\Kcan$.

\subsection{A different positive first jet gives a quartic tail}\label{sec:quarticupper}
The quartic construction uses a different local endpoint, not a more accurate repair of~\eqref{eq:trimerfactors}. Its two internal vector covariance blocks, their reflected copies, and positive scalar/tensor coefficients are given by exact rational functions evaluated at $\bstar$ in the electronic certificate. All internal vector blocks exceed $I/8$ in the stated real convention; the scalar/tensor coefficients and central single-site variance also exceed $1/8$.

Appendix~\ref{app:quartic} displays the endpoint coordinates and identifies the exact data and final positivity certificates.

The central covariance must remain positive on both signs of $\eps$. In real vector coordinates it is
\begin{equation}
 R_B(\eps)=
 \begin{pmatrix}
 a&d\eps&u\eps\\
 d\eps&a&-u\eps\\
 u\eps&-u\eps&\dfrac{2u^2\eps^2}{a-d\eps}
 \end{pmatrix},\qquad a>\abs{d\eps}.
 \label{eq:bridge}
\end{equation}
Its rank is two. The physical complex covariance is $D R_BD^\dagger$, $D=\diag(1,1,-\ii)$. For each vector component, analytic factors are
\begin{align}
 l_+(\eps)&=\sqrt{\frac{a+d\eps}{2}}(A+B),\nonumber\\
 l_-(\eps)&=\sqrt{\frac{a-d\eps}{2}}(A-B)
       -\frac{\ii\sqrt2u\eps}{\sqrt{a-d\eps}}C.
 \label{eq:bridgefactors}
\end{align}
Together with sixty internal factors these give sixty-six actual local factors. The order-$\eps^2$ entry in~\eqref{eq:bridge} is essential for positivity; a signed first-order covariance solution would not suffice.

\paragraph{Populations before coherences.}
Exact first-response identities make all twenty conserved-test responses $O(\eps^2)$. To translate this into spectral stabilizability, resolve the twenty joint energy, total-spin, and reflection-parity sectors at zero. Within each fixed spin/parity block the multiplicity spectrum is simple, with minimum energy spacing two. The corresponding projectors $P_m(\eps)$ and Gibbs scalars $p_m(\eps)$ are analytic near zero. The twenty tests form an invertible population basis: its endpoint determinant is $113400000$. Consequently the diagonal residual coefficients are all $O(\eps^2)$. Table~\ref{tab:population} makes explicit how the tests separate the otherwise degenerate parity sectors.

For $Y=\DD_{\loc}(\rho)$, use the standard spectral compensation~\cite[Eq.~(5) and Proposition 1]{Linowski2023}, only between distinct sectors in the same spin/parity block:
\begin{equation}
 K_{\loc}(\eps)=
 \sum_{m\ne n}\frac{-\ii P_m(\eps)Y(\eps)P_n(\eps)}{p_n(\eps)-p_m(\eps)}.
 \label{eq:spectral-compensation}
\end{equation}
The smallest denominator used at zero has magnitude $1/576$. No division is made across opposite-parity degeneracies, where symmetry makes the numerator zero. Hermitian conjugate terms ensure that $K_{\loc}$ is Hermitian, and
\begin{equation}
 \DD_{\loc}(\rho)-\ii[K_{\loc},\rho]
   =\sum_m y_m(\eps)P_m(\eps)=O(\eps^2).
 \label{eq:localjet}
\end{equation}
Appendix~\ref{app:quartic} specifies the finite population and first-jet checks.

\paragraph{From a residual to an exact generator.}
For this endpoint the unrestricted factor derivative has coercivity $1/248832$, and a right inverse of norm at most $288\sqrt3<500$. On its fixed slice, the analytic implicit-function theorem corrects the sixty-six factors by $\delta_j(\eps)=O(\eps^2)$ to obtain exact stationarity. The assigned tail is at most $\sum_j\norm{\delta_j}_{\Frob}^2/64=O(\eps^4)$. Ordinary centering preserves that tail but changes the coherent term; the full gauge correction must be included. Finally, rescale the \emph{whole generator} by $300/W(\eps)$. Scaling only its dissipator would destroy stationarity, since this dissipator need not separately fix the target.

\subsection{Eight transforms leave only three- and five-body control}\label{sec:filter}
Now start from the canonical centered quartic family, including its gauge correction. Let
\begin{equation}
 \mathcal P_0=\{I,X^{\otimes6},Y^{\otimes6},Z^{\otimes6}\}.
\end{equation}
Average over the four conjugations by $P\in\mathcal P_0$ and their four compositions with $\Theta$. The resulting factors are
\begin{equation}
 \frac1{\sqrt8}PL_jP^\dagger,
 \qquad
 \frac1{\sqrt8}P\Theta L_j\Theta^{-1}P^\dagger.
 \label{eq:eightfactors}
\end{equation}
Each unscaled transform preserves the target, weight, and assigned pair-tail norms. Concatenation with the factors $1/\sqrt8$ therefore preserves the total centered weight and the summed assigned tail. The optimized tail can only decrease; equality of the optimized costs is not required. The coherent term becomes
\begin{equation}
 \overline K=\frac18\sum_{P\in\mathcal P_0}
       P(K-\Theta K\Theta^{-1})P^\dagger.
 \label{eq:eightK}
\end{equation}
Signed time reversal eliminates even weights. The four Pauli conjugations eliminate weight one. On six spins only weights three and five remain. Thus at most $8\cdot66=528$ analytic centered factors realize a five-body coherent generator with tail $O(\eps^4)$. These are algebraic transformations of generators, not a prescription to implement an antiunitary channel in the laboratory.

\subsection{Retaining the same relaxation bound}\label{sec:mixing}
On a smaller common interval both constructed families satisfy
\begin{align}
 \sum_j\norm{[L_j,X]}_{\Frob}^2
 &\ge\tfrac18\norm{X-\Tr(X)I/64}_{\Frob}^2,\label{eq:frame}\\
 I/1152&\preceq\rho(\eps)\preceq2I/9.\label{eq:statebounds}
\end{align}
The exact stationary energy identity is
\begin{equation}
 -2\Rea\Tr[\rho X^\dagger\LL^*(X)]
 =\sum_j\Tr[\rho[L_j,X]^\dagger[L_j,X]].
 \label{eq:energy}
\end{equation}
It uses stationarity of the \emph{total} generator. It need not hold with the dissipator alone in the quartic construction.

For $\Tr(\rho X)=0$, the right side of~\eqref{eq:energy} and~\eqref{eq:frame} give contraction of the weighted Hilbert--Schmidt norm at rate $1/4096$. Weighted Cauchy--Schwarz and trace duality give the prefactor 48; complete positivity and trace preservation give the cap two. Appendix~\ref{app:mixing} records the constants. Every transformed family in~\eqref{eq:eightfactors} satisfies the same pointwise frame bound, so their positive average does too. This proves preservation of~\eqref{eq:relaxation}; it does \emph{not} identify the semigroup of an averaged generator with an average of semigroups.

The quadratic and quartic constructions, combined with~\eqref{eq:floor}, prove Theorem~\ref{thm:main}. The original local family also gives an $O(\abs\eps)$ strict-pair residual under $K=0$, while~\eqref{eq:localjet} gives $O(\eps^2)$ with unrestricted control. Together with Propositions~\ref{prop:linear} and~\ref{prop:quadratic}, these establish the auxiliary residual laws stated after the theorem.

\section{Discussion}\label{sec:discussion}
Theorem~\ref{thm:main} separates two resources that are easily conflated: the Pauli body count of an intrinsic coherent Hamiltonian and the ordinary squared tail of a dissipative covariance. The threshold is not obtained by counting parameters alone. The four-body obstruction uses the complete symmetry-reduced physical response, including ten nonadjacent chirality directions, and an inverse bound that remains valid for singular coherent coefficients. The five-body construction uses a different positive endpoint and a genuine positive first-order family before any global repair is made.

The fixed relaxation requirement rules out interpreting the improvement as merely slowing down the constructed dynamics. Both families obey one common bound uniformly as $\eps\to0$ at the same noise weight. This is uniformity in the joining strength for six spins, not a system-size mixing theorem. The fixed relaxation requirement does not remove the separation. Both powers are attainable with the same bound~\eqref{eq:relaxation}. Nor does that bound force the two constructions to remain near the same generator. A separate retained result gives a quadratic cost near the original product-trimer generator even with unrestricted coherent control and arbitrary small anisotropic joining matrices. That is a neighborhood-constrained problem; the quartic family is not confined to that neighborhood. The archived research notes give the hypotheses for this separate result.

The assumptions also limit the interpretation. The theorem is at six spins and $\bstar=\log2/2$, along the isotropic link $\eps h_{34}$. It does not establish a body-count threshold at other temperatures, in arbitrary anisotropic directions, for larger systems, or for different allowed core patches. The positive families have small \emph{global} jump corrections. They are not scalable strictly local samplers, and the number 528 is an existence bound rather than an implementation-cost estimate. No lower bound on heat, entropy production, work, circuit depth, or finite-time sampling accuracy is inferred from $\tau_2$.

A useful next mathematical question is whether the same separation persists on an explicitly certified, appreciable coupling interval. At present the common interval and quartic upper coefficient are existential. Another is to identify which parts of the positive first-jet construction extend beyond this six-spin symmetry decomposition. Neither question is answered by the determinant's nonzero value or by numerical samples outside the certified intervals.

The result nevertheless gives a complete asymptotic answer to the stated finite problem: coherent terms through four-body order cannot improve the quadratic optimum, whereas five-body control reaches the unrestricted quartic optimum. Appendix~\ref{sec:amplitude}, Eq.~\eqref{eq:necessary-five}, further identifies a necessary order-$\abs\eps$ projected five-body amplitude for every subquadratic-tail stationary family, without interpreting that projection as a thermodynamic cost.

\section{Verification and reproducibility}\label{sec:verification}
Three kinds of evidence support this paper: ordinary analytic proofs, exact finite computations, and scoped Lean proofs. They should not be identified with one another.

The thirty-coordinate first-response certificate in Appendix~\ref{app:rank} is an exact-computation result. Archived replays cover certificate generation, independent physical first-jet reconstruction, the fractions-only inverse and determinant audit, and all $4096$ Pauli-string cases of the eight-transform filter. These checks reproduce the supplied finite evidence; they do not prove the analytic neighborhood, implicit-function branch, or relaxation theorem in a proof assistant. The quartic witness and positive first-jet construction additionally use the earlier exact certificates identified in Appendix~\ref{app:data}; their historical receipts are preserved rather than described as new full replays.

The inherited Lean 4 and mathlib evidence~\cite{Lean2021,Mathlib2020} contains accepted finite inverse and response certificates through the preceding two-body-control analysis, selected archived raw-jet embeddings, centered matrix and Pauli coercivity, jump/gauge and two-factor covariance algebra, and scalar tail consequences under explicit physical premises. Some of these lemmas are used in the analytic arguments above. The historical build statistics and exact pins are recorded in Appendix~\ref{app:data}.

The end-to-end physical exponent law is \emph{not} a Lean theorem. In particular, the new augmented thirty-coordinate certificate has no supplied Lean acceptance. Literal Gibbs-response generation, complete physical symmetry/support identification, the logarithm enclosure used as a physical input, analytic continuation and implicit-function joins, optimized-tail interpretation, and stationary semigroup integration retain documented external bridges. No new Lean compilation was performed in preparing or reviewing this revision. These formalization boundaries do not by themselves identify missing ordinary mathematical arguments: the analytic joins are given in the preceding sections and appendices. The package includes the accepted sources, exact toolchain/dependency pins, claim maps, and historical receipts. The package maps each result to its sources and identifies the date and scope of each check.

\section{Research method and contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI, engineered its prototype orchestration and controls, and supervised research, criticism, repair, formalization, and publication preparation. AI models contributed substantively to hypothesis generation, derivations, code, literature comparisons, criticism, and writing. The underlying workflow included repeated internal development and critical-review passes, including AI reviewers blinded to earlier evaluations. These were internal AI controls, not external human peer review. An independent AI assessment also reviewed the manuscript, evidence, and comparison literature.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited at the points where their results and methods enter, and the contributors to Lean and mathlib. EQP AI supported the research and manuscript preparation. Citation implies neither participation nor endorsement. The analytic arguments outside the stated formal scope have not been independently validated by an external mathematical referee.

The accompanying package preserves editable \LaTeX, exact certificates, a claim-to-source map, review outputs, accepted formal sources and receipts, the unchanged cumulative through DRE12, and comparison full texts with a source/version index. The package records the history and scope of the available checks. A public repository and version identifier remain unassigned. This package is not a newly tested clean-machine Lean release.

\clearpage
\onecolumn
\appendix
\numberwithin{equation}{section}
\section{Canonical gauge and tail conventions}\label{app:gauge}
For a raw factor $L=A+cI$, with $\Tr A=0$ and $c=\Tr L/64$, direct expansion gives
\begin{equation}
 \DD_{A+cI}(\rho)=\DD_A(\rho)-\ii[H_c,\rho],
 \qquad H_c=\frac{\ii}{2}(c^*A-cA^\dagger).
 \label{eq:gauge}
\end{equation}
Thus a raw Hamiltonian $K$ becomes $K+\sum_jH_{c_j}$ after centering. This is the ordinary-trace canonical convention of Ref.~\cite{HaydenSorce2022}, not centering with respect to the target state. Since the identity belongs to every uncentered patch algebra, removing $cI$ leaves the assigned tail unchanged; equivalently, one projects the centered factor onto the traceless patch algebra. Centering also leaves every jump commutator unchanged.

The positive covariance on traceless normalized Hilbert--Schmidt space is independent of the centered factorization. For each assignment, summing $|L_j\rangle\langle L_j|$ over factors assigned to $X$ yields a feasible $C_X$ in~\eqref{eq:sdp}; its contribution is $\Tr[(I-P_X)C_X]$. Conversely, the spectral factorizations of a feasible family $(C_X)$ give a finite factorization with exactly that cost. Compactness follows from $0\preceq C_X\preceq C$ and the finite number of patches. In particular $0\le\tau_2\le W$, and $\tau_2=0$ precisely when the covariance admits individually pair-supported factors. None of this imposes stationarity on an individual factor or patch term.

This is a patch-specific convex-roof construction, not a new general theory of roofs or fidelity. Streltsov, Kampermann, and Bru\ss{} give the general convex-hull/fidelity relation underlying related distance interpretations~\cite[Appendix A]{Streltsov2010}. Only the elementary covariance decomposition~\eqref{eq:sdp} is needed here.

\section{The complete first-response certificate}\label{app:rank}
\subsection{Physical generation and coordinate completeness}
Let $V=h_{34}$ and $H_0=H(0)$. Its distinct energies are
\begin{equation}
 \mathcal E=\{-8,-4,-2,0,2,4\}.
\end{equation}
With exact spectral projectors $P_E$ and $f(x)=e^{-\bstar x}$, the unnormalized Gibbs derivative is computed by divided differences:
\begin{equation}
 R_0=f(H_0),\qquad R_1=\sum_{E,F\in\mathcal E}f[E,F]P_EVP_F,
 \quad
 f[E,F]=\begin{cases}\dfrac{f(E)-f(F)}{E-F},&E\ne F,\\-\bstar f(E),&E=F.\end{cases}
 \label{eq:frechet}
\end{equation}
Normalize by the partition function $Z(0)=144$ and differentiate the partition function. The result has the form $\rho_0\in M_{64}(\mathbb Q)$ and $\rho_1=R+\bstar B$ with rational matrices $R,B$. This calculation, followed by integer Pauli actions on bit-indexed basis states, provides an independent route to all dissipative and coherent response entries. The symbolic variable $b_{\mathrm{jet}}$ (called \texttt{b} in the files) substitutes only for the occurrence of $\bstar$ in this affine expression. The endpoint thermal weights remain fixed rational numbers; varying $b_{\mathrm{jet}}$ is \emph{not} varying the physical temperature.

For an oriented pair $(i,j)$, write $A^a=\sigma_i^a$, $B^a=\sigma_j^a$, and $C^a=\sum_{bc}\varepsilon_{abc}\sigma_i^b\sigma_j^c$. The scalar is $h=\sum_a A^aB^a$. To fix the tensor normalization used by the exact data, take
\begin{equation}
 \begin{aligned}
 T_1&=A^xB^x-A^yB^y,&
 T_2&=A^xB^x+A^yB^y-2A^zB^z,\\
 T_3&=A^xB^y+A^yB^x,&
 T_4&=A^xB^z+A^zB^x,&
 T_5&=A^yB^z+A^zB^y .
 \end{aligned}
\end{equation}
With $F^a=(A^a,B^a,C^a)$, the pair covariance in normalized Hilbert--Schmidt space is
\begin{equation}
 C_{\mathrm{pair}}=\sum_{a,\mu,\nu}V_{\mu\nu}|F^a_\mu\rangle\langle F^a_\nu|
 +q_0|h\rangle\langle h|+q_2\sum_{\ell=1}^{5}w_\ell|T_\ell\rangle\langle T_\ell|,
 \qquad (w_\ell)=(3,1,3,3,3).
 \label{eq:pairbasis}
\end{equation}
This is the convention in the physical response code, not an orthonormal coefficient basis: $\|C^a\|_2^2=2$, $\|h\|_2^2=3$, and $\sum_\ell w_\ell\|T_\ell\|_2^2=30$.

For a pair, the scalar/vector/tensor decomposition and signed time-reversal action give the eight real coordinates $(a,b,c,d,u,v,q_0,q_2)$ of~\eqref{eq:vectorblock}. In these conventions the weight is
\begin{equation}
 3a+3b+6c+3q_0+30q_2.
\end{equation}
Pair reversal sends the vector/scalar/tensor coordinates to $(b,a,c,d,-v,-u,q_0,q_2)$. On the central pair it enforces $a=b$ and $v=-u$, giving six coordinates. The twenty-two raw columns have exact allocation gauges $1=8$ and $9=16$ in zero-based indexing. Columns 1 and 8 generate the same single-site Pauli noise on sites 2 and 5, and columns 9 and 16 do so on sites 3 and 4. The patch assignments differ within each pair of columns, but each column has weight 6 by the formula above. Thus the two eliminations preserve the generator and its weight.

The Heisenberg Hamiltonian and its Gibbs state are real in the computational basis. Each reduced pair direction is invariant under global rotations and time reversal, so it is also invariant under computational-basis conjugation, obtained by removing the global $ii Y$ rotation from $Theta$. Its response to $
ho$ is real and Hermitian. Each chirality contains one $Y$ per Pauli string and is purely imaginary. Its coherent response $-ii[C_t-C_{t'},
ho]$ is therefore real and Hermitian as well.

The ten chirality differences use the following pairs of increasing \emph{one-based} triples:
\begin{equation}
 \begin{gathered}
 (123,456),\ (124,356),\ (125,256),\ (126,156),\ (134,346),\\
 (135,246),\ (136,146),\ (145,236),\ (234,345),\ (235,245).
 \end{gathered}
 \label{eq:triples}
\end{equation}
For each pair $(t,t')$ the column is generated by $-\ii[C_t-C_{t'},\rho]$. The physical response includes all complex pair covariance directions before averaging; the reduced signed span is used for linear algebra only. Positivity is restored when applying the result to an actual generator. No coupling between different assigned patches is introduced by this reduction.

\subsection{The \texorpdfstring{$17+13$}{17+13} test}
The rows below use zero-based row-major indices for the $64\times64$ physical response, exactly as in the code:
\begin{align}
 r_0={}&(1170,1365,1950,1430,1105,853,746,1625,725,1386,1369,876,408,418,715,202,851),\nonumber\\
 r_1={}&(1638,924,1434,469,910,330,1449,732,729,264,756,144,96),\label{eq:rowsets}\\
 J={}&(0,1,2,15,16,17,18,19,21,22,23,24,25,26,27,28,29).\nonumber
\end{align}
Here $J$ is the seventeen-column pivot set of $Z_0=M_0[r_0,:]$. Set
\begin{equation}
 U=M_0[:,J](Z_0[:,J])^{-1},\qquad
 QY=Y[r_1]-U[r_1]Y[r_0].
\end{equation}
The exact certificate verifies $M_0=UZ_0$ in all $122880$ entries, gives both inverse orders of the pivot block, and supplies a $30\times13$ kernel basis $N$. Writing $M_1=M_r+b_{\mathrm{jet}}M_b$, it then gives the two rational $13\times13$ matrices
\begin{equation}
 S_0=QM_rN,\qquad S_1=QM_bN.
\end{equation}
The determinant $p(b_{\mathrm{jet}})=\det(S_0+b_{\mathrm{jet}}S_1)$ has degree eleven, within the a priori bound thirteen. Fourteen exact interpolation values determine it; two further exact values are controls in the generating calculation.

To certify its value at the physical temperature, use
\begin{equation}
 \bstar=\operatorname{atanh}(1/3)
 =\sum_{j=0}^{\infty}\frac{1}{(2j+1)3^{2j+1}}.
 \label{eq:beta-series}
\end{equation}
The first 120 terms and a positive geometric remainder give a directed rational interval. Interval evaluation makes $p(\bstar)$ strictly negative. Its approximate value, $-3.4295144801282487\times10^{-54}$, is not the certificate and is not an inverse-norm estimate. The fractions-only verifier uses separate Gaussian elimination, checks both inverse orders and the kernel, re-evaluates fourteen determinant nodes, and uses an independent 100-term enclosure as well as reconstructing the stored 120-term interval.

The independent physical program reconstructs all $12288$ density-array entries and $491520$ dissipative response entries used by the parent first jet, rebuilds the chirality matrices, checks the full augmented endpoint, and checks all 338 quotient coefficients. The generating certificate, physical regeneration, and fractions-only audit agree exactly. Their current replay outputs are separate from the original accepted files.

These finite facts imply invertibility of~\eqref{eq:desingularized} at zero. Analyticity of the literal finite-dimensional Gibbs state then supplies a bounded inverse nearby. The resulting lower bound is uniform over all coefficient vectors at each nonzero $\eps$; it does not expand the coefficients of a competitor in a Taylor series. This is why a generator chosen discontinuously or with divergent coherent coefficients remains covered. It is also why an exact rank test, without additional analytic estimates, gives no explicit common radius.

\section{The conserved quadratic witness}\label{app:witness}
\subsection{A finite polynomial prescription}
Let $q(x)=\prod_{E\in\mathcal E}(x-E)$ and let $p_E(x)$ be the Lagrange interpolation polynomial on $\mathcal E$. Define
\begin{equation}
 d(x)=\sum_{E\in\mathcal E}\frac{p_E(x)}{q'(E)},\qquad
 B(\eps)=\frac{q(H(\eps))d(H(\eps))}{\eps}.
\end{equation}
Since $q(H_0)=0$, the apparent singularity is removable and $B(\eps)$ is a finite matrix polynomial. Let $\Pi_j$ be the total-spin projectors, with $(\sum_i\boldsymbol\sigma_i)^2$ eigenvalue $4j(j+1)$.

Fourteen tests are $p_E(H)\Pi_j$ for
\begin{equation}
\begin{gathered}
 (-8,0),(-8,1),(-4,0),(-4,1),(-2,1),(-2,2),(0,0),\\
 (0,1),(2,1),(2,2),(4,0),(4,1),(4,2),(4,3).
\end{gathered}
\end{equation}
Six additional tests $p_E(H)B\Pi_j$ separate the doubled classes at $E=-4,-2,2$, with their two indicated spin values. Denote the resulting twenty polynomials by $O_a(\eps)$. They commute with $H(\eps)$; $p_E(H(\eps))$ is not asserted to remain a spectral projector when $\eps\ne0$.

The exact normal-form file supplies rational row transforms $U_{i,r,a}$. Retain its first eighteen rows, with orders
\begin{equation}
 (v_i)=(0,0,0,0,0,0,0,1,1,1,1,2,2,2,2,2,2,2),
\end{equation}
and define
\begin{equation}
 \Omega_2(\eps)=\sum_{i=1}^{18}c_i\eps^{2-v_i}
          \sum_{r=0}^{v_i}\sum_{a=1}^{20}U_{i,r,a}\eps^r O_a(\eps).
 \label{eq:omega-prescription}
\end{equation}
All powers are nonnegative. In row order, the coefficients are
\begin{equation}
\begin{split}
(c_i)=\frac1{10^6}(&5367,3284,1263,24213,11460,-321,1162,0,28465,\\
&-3405,295,-184841,85568,25106,149552,-98052,151959,104259).
\end{split}\label{eq:omega-coefficients}
\end{equation}
Appendix~\ref{app:data} identifies the transform and coefficient files and their checksum manifest. The identities use exact rational arithmetic and directed enclosures. Ordinary double precision does not certify the cancellations in the transform.

\subsection{Full-cone positivity and remainder}
For real $\eps$, the witness is invariant under rotations and spin time reversal because $H$, the total-spin projectors, and the real polynomial continuation in its definition are invariant. For the unnormalized state $R(\eps)=e^{-\bstar H(\eps)}/144$, the 1440 denominator-cleared identities in the transform certificate cancel response orders zero and one. At order two, each of the five real vector dual blocks $F$ exceeds $I/200$, and each scalar and tensor response exceeds $1/200$. In the normalized Pauli convention, the vector Gram is congruent to $F$ by
\begin{equation}
 \frac1{\sqrt3}\diag(1,1,1/\sqrt2),
\end{equation}
while the scalar and tensor eigenvalues are their response coefficients divided by 3 and 30. The complete complex $15\times15$ Gram therefore exceeds $I/6000$. Averaging a rank-one covariance of an arbitrary complex pair operator preserves its response and weight, so this is a bound on the entire pair cone, not merely on symmetric competitors.

Write $t=\abs\eps$, $C_3=3681180574$, and $M_2=288K_2$. The third-order response is evaluated separately. On the complex unit circle, $\norm{H(\eps)}_{\op}\le11$ and $\norm{R(\eps)}_1<36$. A normalized-Hilbert--Schmidt unit pair factor has operator norm at most two, so its dissipator response has trace norm at most $8\norm R_1$. Together with the polynomial observable bound this gives the Cauchy majorant $M_2$. For the response Gram $G_X$, the resulting estimate is
\begin{equation}
 \frac{\norm{G_X(\eps)-\eps^2G_{X,2}}_{\op}}{t^2}
 \le C_3t+\frac{M_2t^2}{1-t}<\frac1{12000}
 \qquad(0<t\le10^{-14}).\label{eq:witness-remainder}
\end{equation}
The exact value of $K_2$ is given in~\eqref{eq:quartic-explicit}. The positive real partition normalization has value one at zero and logarithmic derivative bounded by $3\bstar$, hence is less than two on this interval. Dividing the remaining $1/12000$ Gram margin by that normalization proves~\eqref{eq:witness}.

The physical response and the analytic Cauchy bound are premises beyond the scalar arithmetic checked in the inherited formal files. The interval coefficients and denominator checks are exact computational evidence; they are not replaced by a sampled eigenvalue plot.

\section{Factor submersion and centered repair}\label{app:submersion}
Let $\rho\succeq mI$ and suppose centered factors $l_j$ dominate the single-site Pauli frame with coefficient $\alpha$: for every complex-linear matrix map $T$,
\begin{equation}
 \sum_j\norm{T(l_j)}_{\Frob}^2
 \ge\alpha\sum_{s,a}\norm{T(\sigma_a^{(s)})}_{\Frob}^2.
 \label{eq:covframe}
\end{equation}
For the dissipative-response derivative with traceless factor variations, define
\begin{equation}
 G_O(L)=OL\rho-\tfrac12L(\rho O+O\rho),\qquad
 (U_c^*O)_j=2P_0G_O(l_j).
\end{equation}
The adjoint is with respect to real Frobenius pairings, and $O$ is traceless Hermitian. For a Hermitian Pauli involution $S$, $\Tr G_O(S)=\Tr(\rho[O,S])/2$ is purely imaginary. The scalar removed by $P_0$ therefore cancels in
\begin{equation}
 S P_0G_O(S)+(P_0G_O(S))^\dagger S
 =SG_O(S)+G_O(S)^\dagger S
 =\{SOS-O,\rho\}.
 \label{eq:anticommutator}
\end{equation}
On Hermitian matrices the anticommutator with $\rho$ has smallest singular value at least $2m$. The left side costs at most $2\norm{P_0G_O(S)}_{\Frob}$. Hence
\begin{equation}
 \norm{P_0G_O(S)}_{\Frob}\ge m\norm{SOS-O}_{\Frob}.
\end{equation}
Pauli expansion gives, for traceless $O$,
\begin{equation}
 \sum_{s,a}\norm{\sigma_a^{(s)}O\sigma_a^{(s)}-O}_{\Frob}^2
 \ge8\norm O_{\Frob}^2.
\end{equation}
Using~\eqref{eq:covframe} proves
\begin{equation}
 \norm{U_c^*O}_{\mathrm{family},\Frob}^2
 \ge32\alpha m^2\norm O_{\Frob}^2.
 \label{eq:generalcoercivity}
\end{equation}
At the product-trimer endpoint $\alpha=1/8$ and $m=1/576$, yielding $1/82944$ and a right inverse bounded by 288. This argument uses neither an interior point of the full global covariance cone nor an inference from primitivity to surjectivity.

Take the fixed right inverse $B_c=U_c^*(U_cU_c^*)^{-1}$ and restrict corrections to $\delta=B_cz$. The stationary-response map has derivative $I$ in $z$ at the endpoint, giving the branch by the real-analytic implicit-function theorem. Separately, the archived Duhamel and contraction estimates (Appendix~\ref{app:data}) apply to a general real joining matrix $J$ with $\norm J_{\Frob}\le10^{-12}$ and gives
\begin{equation}
 \frac{T}{300}\le2646000000\norm J_{\Frob}^2.
\end{equation}
Specializing $J=\eps I_3$ yields~\eqref{eq:quad-explicit}. This specialization is the only direction needed here. Centered variations make the repaired dissipator separately stationary with canonical coherent term zero; the general anisotropic statement does not extend the four-/five-body lower classification beyond its isotropic hypotheses.

\section{Positive first-jet data and quartic repair}\label{app:quartic}
\subsection{Endpoint prescription and checks}
The machine-readable endpoint file gives the free rational coordinates, the exact linear solution over $\mathbb Q(b_{\mathrm{jet}})$, all forty physical covariance coordinates, the two bridge slopes $(d,u)$, and the scale fixing $W=300$. It is evaluated at $b_{\mathrm{jet}}=\bstar$ only. Two real internal vector blocks $P,Q$ are placed on $12,23$; their reflected copies are placed on $56,45$ with the reversal rule in Appendix~\ref{app:rank}. The physical complex covariance is $D R D^\dagger$, $D=\diag(1,1,-\ii)$. Directed interval certificates prove $P,Q\succ I/8$ and the corresponding scalar/tensor and bridge single-site coefficients greater than $1/8$.

For orientation, the two internal blocks in the real convention are
\begin{equation}
 R=\begin{pmatrix}a&d&u\\d&b&v\\u&v&c\end{pmatrix}.
\end{equation}
Table~\ref{tab:endpoint} displays their coordinates and the bridge data. The exact endpoint is defined by the arrays \texttt{x0} and \texttt{x1\_bridge\_d\_u} in \texttt{exact\_tangent\_baseline.json}, not by these rounded numbers. The first eight entries of \texttt{x0} specify $P$, the next eight specify $Q$, and the last specifies the bridge variance $a$. The two slope entries are $(d,u)$ in~\eqref{eq:bridge}. Apply the reversal rule of Appendix~\ref{app:rank} to the reflected pairs. This prescription and the stated scalar/vector/tensor basis fix the covariance without selecting a unique factorization.

\begin{table}[tb]
\centering\small
\caption{Quartic local endpoint in the real vector convention, evaluated at $b_{\mathrm{jet}}=\beta_*$ and rounded to six decimals for display only. The exact functions, not this table, define the generator and certify positivity and first-order cancellation. Scalar and tensor rates are $q_0,q_2$.}
\label{tab:endpoint}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
 & $a$ & $b$ & $c$ & $d$ & $u$ & $v$ & $q_0$ & $q_2$\\
\midrule
$P$ & 4.447560 & 2.626643 & 3.233713 & -3.213237 & 3.592361 & -2.715902 & 0.197367 & 0.197367 \\
$Q$ & 13.214633 & 15.884527 & 1.409887 & 4.780063 & 1.996987 & -2.819789 & 0.197367 & 0.197367 \\
\bottomrule
\end{tabular}
\par\smallskip
Bridge: $a=0.197367$, $d=-9.685050$, $u=2.114666$ in Eq.~\eqref{eq:bridge}.
\end{table}

The endpoint arrays define the covariance. The staged receipts listed in Appendix~\ref{app:data} check the symmetry, directed positivity intervals, and physical response of that same endpoint.

Sixty fixed internal Cholesky/scalar/tensor factors and the six factors~\eqref{eq:bridgefactors} form the local branch. The exact rank-two factorization of~\eqref{eq:bridge} is valid whenever $a>\abs{d\eps}$. This positivity interval alone is not an interval for the final stationary construction.

In the full forty-channel convention the conserved-test response matrices satisfy
\begin{equation}
 A_0x_0=0,\qquad A_1x_0+A_0x_1=0,\qquad W(x_0)=300.
 \label{eq:tangentidentities}
\end{equation}
The physical response data were independently assembled through order three; the retained final validator checks these identities over $\mathbb Q(b_{\mathrm{jet}})$. Historical exploratory files marked invalid, rejected, or positivity pending are not substitutes for the final positivity and symmetry certificates. The evidence map identifies the accepted combination explicitly.

\subsection{Population completeness and compensation}
The endpoint projector audit resolves the identity into twenty joint $(E,j,\text{reflection parity})$ sectors, each of rank $2j+1$. Within each fixed spin/parity block the energy multiplicities are simple. Analytic perturbation theory therefore gives projectors $P_m(\eps)$ of the same ranks on a neighborhood of zero. The local residual $Y$ lies in the commutant of global rotations and reflection, so $P_mYP_m=y_mP_m$ and cross-parity matrix elements vanish.

In a doubled $(E,j)$ class, the first test sums the two parity populations, whereas the additional test weights them by the two eigenvalues of $B(0)$. Table~\ref{tab:population} shows that these eigenvalues are distinct in each of the six doubled classes. The corresponding two rows are proportional to $(1,1)$ and $(b_+,b_-)$, with nonzero rank factors $2j+1$. The remaining eight classes are singletons. Thus the saved population matrix has a transparent blockwise interpretation, in addition to its exact determinant and inverse checks.

\begin{table}[tb]
\centering\small
\caption{The six doubled energy/spin classes at $\eps=0$. The eigenvalues $b_+$ and $b_-$ of $B(0)$ distinguish reflection parity. Together with the eight singleton classes, these yield the twenty independent population coordinates. Values are exact; no plot or small-denominator inference is used.}
\label{tab:population}
\begin{tabular}{@{}rrrr@{}}
\toprule
Energy $E$ & Spin $j$ & $b_+$ & $b_-$\\
\midrule
$-4$ & $0$ & $1$ & $-1$ \\
$-4$ & $1$ & $\frac{1}{3}$ & $- \frac{1}{3}$ \\
$-2$ & $1$ & $- \frac{11}{9}$ & $-1$ \\
$-2$ & $2$ & $1$ & $\frac{1}{3}$ \\
$2$ & $1$ & $- \frac{1}{3}$ & $\frac{1}{3}$ \\
$2$ & $2$ & $1$ & $-1$ \\
\bottomrule
\end{tabular}
\end{table}

The population matrix
\begin{equation}
 T_{am}(\eps)=\Tr[O_a(\eps)P_m(\eps)]
\end{equation}
has $\det T(0)=113400000$ and a supplied exact inverse. The fourteen energy/spin tests select the occupied classes; the six additional tests separate the doubled parity classes. Thus $T(\eps)$ has a bounded analytic inverse near zero, and~\eqref{eq:tangentidentities} gives $y_m=O(\eps^2)$. This is the degeneracy check required before applying spectral compensation. It would be insufficient merely to cancel residual entries between unequal Gibbs eigenvalues.

For distinct sectors in the same spin/parity block, $\abs{p_n(0)-p_m(0)}\ge1/576$. Their analytic nonvanishing makes~\eqref{eq:spectral-compensation} well defined, and direct multiplication yields~\eqref{eq:localjet}. The formula and the blockwise obstruction are those of spectral stabilizability~\cite{Linowski2023}; the finite positive family and complete population checks are the specific input here.

\subsection{Exact factor correction}
Let $U$ be the unrestricted factor derivative at this new endpoint. Its real adjoint is $(U^*O)_j=2G_O(l_j)$. The retained Pauli-frame estimate gives
\begin{equation}
 \norm{U^*O}_{\mathrm{family},\Frob}^2
 \ge\frac1{248832}\norm O_{\Frob}^2,
 \qquad B=U^*(UU^*)^{-1},\quad\norm B\le288\sqrt3.
\end{equation}
For the local factors $l_j(\eps)$, consider
\begin{equation}
 F(\eps,\delta)=\sum_j\DD_{l_j(\eps)+\delta_j}(\rho(\eps))
                  -\ii[K_{\loc}(\eps),\rho(\eps)].
\label{eq:IFTmap}
\end{equation}
On the fixed slice $\delta=Bz$, the derivative in $z$ at $(0,0)$ is $I$. Since $F(\eps,0)=O(\eps^2)$, the analytic solution obeys $z(0)=z'(0)=0$. It yields actual complex factors with $\delta=O(\eps^2)$, so complete positivity is automatic. If $F(\eps,0)=\eps^2R_2+O(\eps^3)$, the selected branch has leading correction $-\eps^2BR_2$; this does not assert optimization of its coefficient.

After centering, assign every factor to its original pair. Its off-pair component is exactly that of $\delta_j$. Hence $T\le\norm\delta_{\mathrm{family},\Frob}^2/64=O(\eps^4)$. The centered weight is analytic and equals 300 at zero. Multiplying the whole generator by $\alpha(\eps)=300/W(\eps)>0$, or equivalently multiplying all factors by $\sqrt\alpha$ and the raw coherent term by $\alpha$, preserves stationarity. Canonical centering then includes the gauge term~\eqref{eq:gauge}. Finally apply~\eqref{eq:eightfactors} to this canonical family. All restrictions are on finitely many neighborhoods containing zero, so a common two-sided neighborhood exists. No numerical common radius is obtained from this argument.

\section{Relaxation and its preservation under averaging}\label{app:mixing}
For a stationary GKSL generator, the Heisenberg product identity gives
\begin{equation}
 \LL^*(X^\dagger X)-\LL^*(X^\dagger)X-X^\dagger\LL^*(X)
 =\sum_j[L_j,X]^\dagger[L_j,X].
\end{equation}
Pairing with $\rho$ and using $\LL(\rho)=0$ proves~\eqref{eq:energy}. This cancellation uses the full generator even when the coherent compensation does not commute with the target.

Set $\norm X_{\rho,2}^2=\Tr(\rho X^\dagger X)$ and suppose $\Tr(\rho X)=0$. For $Y=X-\Tr(X)I/64$, weighted variance minimization gives
\begin{equation}
 \norm X_{\rho,2}^2\le\Tr(\rho Y^\dagger Y)
 \le\frac29\norm Y_{\Frob}^2.
\end{equation}
Equations~\eqref{eq:frame}--\eqref{eq:energy} therefore imply
\begin{equation}
 -\Rea\Tr[\rho X^\dagger\LL^*(X)]
 \ge\frac{1/1152}{16(2/9)}\norm X_{\rho,2}^2
 =\frac1{4096}\norm X_{\rho,2}^2.
\end{equation}
The zero-$\rho$-mean space is invariant, so integration gives weighted-norm contraction at this rate, without assuming that $\LL$ is normal. For a Hermitian observable $A$ with $\norm A_{\op}\le1$, its centered weighted norm is at most one. The dual norm of $\sigma-\rho$ is bounded by $\sqrt{2/(1/1152)}=48$: use $\Tr[(\sigma-\rho)^2]\le2$ and $\rho\succeq I/1152$. Trace duality gives $48e^{-s/4096}$, and the distance between density matrices is at most two. This proves~\eqref{eq:relaxation}.

At zero, the factor frame supplies a strict margin; continuity of the finite analytic factor family and the weight normalization give~\eqref{eq:frame} on a smaller interval. Unitary and antiunitary target symmetries preserve Frobenius norms, ordinary trace centering, and the commutator frame after transforming $X$ inversely. Each of the eight transformed families therefore has the same inequality. Adding their squared commutators with weights $1/8$ preserves the bound, and the state bounds are unchanged. This argument preserves a generator coercivity inequality; a trace-mixing estimate with prefactor greater than one, by itself, would not justify averaging generators.

\section{Electronic evidence and reproducibility map}\label{app:data}
The following paths are relative to the accompanying editable package. The root manifest \path{CURRENT_PACKAGE_SHA256.json} gives the exact SHA-256 for each listed file. The package also includes the full cumulative archive and a claim-to-source map.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Purpose & Files in the review package\\
\midrule
Complete first-response data & \path{evidence/DRE12/inputs/exact_full_response_first_jet.json.gz} and \path{evidence/DRE12/results/exact_augmented_rank_certificate.json}\\[3pt]
Independent response and arithmetic & \path{evidence/DRE12/code/independent_physical_first_jet.py}, \path{verify_certificate_fractions.py} and \path{run_checks.py} in that code directory\\[3pt]
Conserved polynomial transform & \path{evidence/DRE8/results/exact_normal_form.json.gz}\\[3pt]
Quadratic witness and remainder & \path{evidence/DRE10/results/quadratic_dual_certificate.json} and \path{quadratic_transform_certificate.json} in that results directory\\[3pt]
Positive local endpoint & \path{evidence/DRE10/results/exact_tangent_baseline.json} and \path{baseline_symmetry_certificate.json} in that directory. The \path{call2/} subdirectory contains \path{decimal_interval_certificate.json} and \path{FINAL_VALIDATION.json}\\[3pt]
Analytic quartic construction & \path{evidence/DRE10/derivations/QUARTIC_OPTIMUM_THEOREM.md}\\[3pt]
Quantitative centered repair & \path{evidence/DRE9/derivations/FIXED_RATE_REPAIR_THEOREM.md}, Sections 4--6, and \path{evidence/DRE11/derivations/CENTERED_FACTOR_SUBMERSION.md}\\[3pt]
Formal scope and historical acceptance & \path{evidence/FINAL_LEAN/CLAIM_MAP.json}, \path{SOURCE_FIDELITY.md}, and \path{clean-replay/REBUILD_RECEIPT.json}\\
\bottomrule
\end{tabularx}
\end{center}

The fixed-temperature first-jet input has SHA-256
\begin{center}\small\ttfamily
0fbac5f7c6454944735b69c450ae8fb6591e51f6ff2f79760ae20ff7137325f6.
\end{center}
The archived formal verification used Lean 4.34.1 and mathlib commit \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}. The exact compiler and dependency pins are in \path{evidence/FINAL_LEAN/DEPENDENCY_PINS.json}.

The supplied clean-replay receipt reports 59 source/audit modules and 2,375 theorem/lemma declarations, including 102 inherited declarations counted once, with only the foundational axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Declaration counts describe the archive, not independent physical theorems.

Saved DRE12 replay receipts and the exact table data accompany the source files. The original DRE10 and Lean receipts document their own runs. The package also records the literature versions consulted.

\section{Retained explicit bounds}\label{app:constants}
The archived quantitative contraction proof and its centered-factor extension (Appendix~\ref{app:data}) give the following bound via $J=\eps I_3$. Its constant and radius use those estimates in addition to the qualitative implicit-function argument in Appendix~\ref{app:submersion}:
\begin{equation}
 F_{0,\rel}(\eps)\le7938000000\,\eps^2,
 \qquad \abs\eps\le10^{-12}/\sqrt3.\label{eq:quad-explicit}
\end{equation}
For $0<\abs\eps\le10^{-14}$, an explicit unrestricted lower bound is
\begin{align}
 F_6(\eps)&\ge c_4\eps^4,\label{eq:quartic-explicit}\\
 c_4&=\frac{1}{4353(24000K_2)^2},\nonumber\\
 K_2&=\frac{826264374470623686513314911811}{1677721600000}.
 \nonumber
\end{align}
The large and small constants are certificates of existence, not practical performance estimates. The four-body lower constant and its neighborhood remain existential.

\section{A necessary five-body amplitude}\label{sec:amplitude}
The same argument gives more than a dichotomy. Let $\mathfrak T$ be the full rotation, signed time-reversal, and reflection projection of the canonical Hamiltonian. On six spins,
\begin{equation}
 \mathfrak T K=K_3+K_5,\qquad \chi_5(K)=\norm{K_5}_{\op}.
 \label{eq:chi5}
\end{equation}
For an arbitrary generator $\LL$ of weight $W$, put $r=\norm{\LL(\rho)}_1$. Take an optimal assignment in~\eqref{eq:sdp} and average its positive covariances together with their patch labels. This preserves the assigned cost, by linearity and symmetry of the patch projections. Spectral factorization of each averaged covariance gives a finite family with assigned cost $\tau_2$. Applying the four-body estimate after dropping $K_5$ then gives, with $a=\gamma\abs\eps$,
\begin{equation}
\begin{split}
 a(W-\tau_2)\le{}&64\sqrt{(W-\tau_2)\tau_2}+128\tau_2\\
 &+r+2\chi_5(\Kcan).
\end{split}\label{eq:amplitude-frontier}
\end{equation}
Thus a stationary $W=300$ family with $\tau_2=o(\eps^2)$ must satisfy
\begin{equation}
 \liminf_{\eps\to0}\frac{\chi_5(\Kcan)}{\abs\eps}\ge150\gamma.
 \label{eq:necessary-five}
\end{equation}
For $\tau_2=O(\eps^4)$ the pointwise form is $\chi_5\ge150\gamma\abs\eps-O(\eps^2)$. This is a necessary condition, not a sufficient-control theorem or an attained frontier. The weight-five projection is not asserted contractive in operator norm, and $\chi_5$ is not identified with the distance to $\HH_{\le4}$. The full projection in~\eqref{eq:chi5} is also different from the eight-transform upper-construction filter of Section~\ref{sec:filter}.

\end{document}